\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=16.05cm,textheight=25.0cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Assouad dimension under holomorphic motions},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Holomorphic motions, Assouad dimension, inf-harmonic functions, dimension realization}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Assouad dimension under holomorphic motions]{Assouad dimension under holomorphic motions}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\begin{document}
\begin{abstract}
We prove that the reciprocal of the Assouad dimension of a bounded planar set under a holomorphic motion is an infimum of positive harmonic functions, unless the dimension vanishes identically, answering a question of Menssen and Younsi. For symmetric motions of real sets the harmonic majorants can be chosen symmetric and attain equality at each parameter. We also characterize the joint realizability of packing, upper box, quasi-Assouad, and Assouad dimension functions when the last is uniformly below two or identically two, and obtain an unrestricted joint characterization of the first three.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Holomorphic motions originated in the study of rational maps by Ma\~n\'e, Sad and Sullivan \cite{MSS}. S\l{}odkowski's sphere extension theorem links parameter dependence to quasiconformal distortion (see \cite[Section 1]{MY}), making it possible to investigate the variation of dimension across an entire family.

A holomorphic motion of the sphere $\widehat{\C}$ over the unit disk $\mathbb D$ is a family $f_\lambda$ with $f_0$ the identity, each $f_\lambda$ injective, and $\lambda\mapsto f_\lambda(z)$ holomorphic for each $z$. We use the normalization fixing $0,1,\infty$; arbitrary planar motions fixing infinity can be normalized by similarities in the range, which do not affect any of the dimensions considered. For a bounded set $E\subset\C$, let $E_\lambda=f_\lambda(E)$.

A positive function $u$ on $\mathbb D$ is inf-harmonic if it is the pointwise infimum of a family of positive harmonic functions. Fuhrer--Ransford--Younsi \cite[Theorems 1.3 and 1.4]{FRY} proved that the reciprocal upper box and packing dimension functions of holomorphically moving sets are inf-harmonic when nonzero, and their Theorem 1.7 gives a simultaneous realization of packing and Hausdorff dimension. Menssen--Younsi \cite[Theorem 1.9]{MY} established the corresponding inf-harmonic property for the quasi-Assouad dimension, together with a symmetric version in their Theorem 1.13. They left open the same assertion for the full Assouad dimension (Question 1.11). Their question is stronger than two-parameter distortion inequalities: the corresponding quasiconformal distortion bounds for Assouad dimension already follow from Chrontsios Garitsis--Tyson \cite[Theorem 1.2]{CGT}. We give an affirmative answer by using separated samples at arbitrary relative scales. The essential point is to bound the sum of variable normalized radii, rather than imposing a common image radius or a prescribed relation between the absolute and relative scales.

Let $N_r(F)$ denote the minimum number of sets of diameter at most $r$ covering $F$. The full Assouad dimension $\dim_A E$ is the infimum of $s\ge0$ for which
\[
 N_r(E\cap B(x,R))\le C(R/r)^s
 \quad (x\in E,\ 0<r<R)
\]
with a constant independent of $x,r,R$. For bounded sets it makes no difference if $R$ is bounded above by a fixed positive number exceeding the diameter. Equivalently one can use the cardinality of $r$-separated samples in such balls: a diameter-$r/2$ covering bounds their cardinality, and a maximal $r$-separated sample gives a covering of diameter $2r$. Fixed multiplicative changes in the radii preserve the exponent. For $\theta>0$ let $d_\theta$ be the analogous infimum restricted to $0<r<R^{1+\theta}<R<1$. The quasi-Assouad dimension is $\dim_{qA}E=\lim_{\theta\downarrow0}d_\theta$. We use the usual covering definitions for upper and lower box dimensions and the Hausdorff and packing dimensions.

We obtain harmonic support at each parameter for the reciprocal full Assouad dimension in the positive case. The inverse question of realizing several compatible dimension functions together is addressed in Theorem~\ref{real}.

\begin{theorem}\label{main}
For every bounded planar $E$ and normalized holomorphic motion, $D(\lambda)=\dim_A E_\lambda$ is either identically zero or everywhere positive. In the positive case, for every $a\in\mathbb D$ there exists a positive harmonic function $h_a$ on $\mathbb D$ with
\[
 h_a(\lambda)\ge 1/D(\lambda)\quad(\lambda\in\mathbb D),
 \qquad h_a(a)=1/D(a).
\]
In particular, $1/D(\lambda)=\inf_{a\in\mathbb D}h_a(\lambda)$. If $E\subset\R$ and the motion satisfies $f_{\overline\lambda}(\overline z)=\overline{f_\lambda(z)}$, the functions $h_a$ can be chosen symmetric with respect to complex conjugation, including when $a$ is nonreal.
\end{theorem}

Our second result characterizes simultaneous realizability of four dimension functions when $\sup A<2$ or $A\equiv2$, and gives the unrestricted characterization for the first three.
\begin{theorem}\label{real}
Let $P,B,Q,A:\mathbb D\to[0,2]$ be functions satisfying either $\sup_{\lambda\in\mathbb D}A(\lambda)<2$ or $A\equiv2$. There exists a compact planar set $E$ and normalized holomorphic motion such that
\[
 (\dim_P E_\lambda,\overline{\dim}_B E_\lambda,
 \dim_{qA} E_\lambda,\dim_A E_\lambda)
 =(P(\lambda),B(\lambda),Q(\lambda),A(\lambda))
\]
for every parameter if and only if the following conditions hold:
\begin{enumerate}
\item $0\le P\le B\le Q\le A\le2$, and $B\equiv0$ implies $Q\equiv0$;
\item each function is identically zero or everywhere positive with inf-harmonic reciprocal.
\end{enumerate}
Moreover the realization can satisfy $\dim_H E_\lambda=\underline{\dim}_B E_\lambda=P(\lambda)$. In particular the first three functions admit exactly the analogous necessary conditions without any uniform gap from two.
\end{theorem}
For the pointwise-subcritical regime $A(\lambda)<2$ with $\sup_{\lambda\in\mathbb D}A(\lambda)=2$, Section~\ref{sec:real} identifies an obstruction to the grid construction.

Section~\ref{sec:support} proves a variable-metric harmonic support lemma; Section~\ref{sec:motion} applies it to holomorphic motions, quasicircles, and symbolic ultrametrics. Section~\ref{sec:real} proves the joint realization theorem by separating absolute and relative scales in the similarity-set model of \cite[Section 8]{FRY}.

\section{Harmonic support from separated samples}\label{sec:support}
\begin{lemma}\label{support}
Let $U$ be a connected planar domain and $(E,d_\lambda)$ a family of bounded metric spaces on a common nonempty underlying set, with finite Assouad dimensions $D(\lambda)$. Suppose $D(a)>0$ at some $a\in U$. For each $j$ choose $N_j$ points $x_{ji}$ in $B_a(z_j,R_j)$ separated by at least $r_j>0$, with
\begin{equation}\label{samples}
 R_j/r_j\longrightarrow\infty,\qquad
 \frac{\log N_j}{\log(R_j/r_j)}\longrightarrow D(a).
\end{equation}
Assume there are positive scale functions $L_j(\lambda)$ and $t_{ji}(\lambda)$ such that $\log t_{ji}$ is harmonic, and the numbers $t_{ji}(a)$ are comparable to $r_j/R_j$ uniformly in $j,i$. On each compact parameter set assume a constant $C\ge1$ bounds
\begin{equation}\label{sep}
 t_{ji}\le C,\quad d_\lambda(x_{ji},z_j)\le CL_j,\quad
 d_\lambda(x_{ji},x_{jk})\ge C^{-1}L_j\max(t_{ji},t_{jk})\quad(i\ne k).
\end{equation}
Then $D$ is everywhere positive and has a positive harmonic reciprocal majorant $h_a$ attaining equality at $a$.
\end{lemma}
\begin{proof}
First, samples satisfying \eqref{samples} exist whenever $D(a)>0$. For an increasing sequence $s_j<D(a)$ of positive exponents tending to $D(a)$, the separated-sample form of the definition fails with arbitrarily large constants. Choose a sample with $N_j>j(R_j/r_j)^{s_j}$. An exponent $b>D(a)$ provides a uniform bound $N_j\le C_b(R_j/r_j)^b$, so the scale ratio tends to infinity. The lower and upper logarithmic ratios tend respectively to at least $D(a)$ and at most every $b>D(a)$. This yields \eqref{samples} and $N_j\to\infty$.

Fix $\lambda$ and write $D=D(\lambda)$. Choose $s>b>D$. Use the common $C$ at this parameter to split the samples into layers
\[
 C2^{-\ell-1}<t_{ji}\le C2^{-\ell},\qquad \ell=0,1,\ldots .
\]
The sample lies in the ball of radius $CL_j$ and points of a given layer have mutual separation at least $2^{-\ell-1}L_j$. The exponent $b$ separated-point estimate therefore bounds the cardinality of the layer by $C'_{b,\lambda}2^{\ell b}$. The constant also covers the initial bounded ratios of the two scales. Multiplying by the maximal $s$-th power of $t_{ji}$ in that layer and summing a convergent geometric series gives
\begin{equation}\label{powers}
 \sup_j\sum_{i=1}^{N_j} t_{ji}(\lambda)^s
 \le C_{s,\lambda}<\infty.
\end{equation}
Estimate \eqref{powers} accommodates distinct normalized radii $t_{ji}$ in each sample at unrestricted relative scales $0<r_j<R_j$.

For any positive numbers $b_i$ and probabilities $p_i$, the entropy inequality is
\[
 -\sum_i p_i\log p_i+\sum_i p_i\log b_i\le\log\sum_i b_i.
\]
Indeed, if $q_i=b_i/\sum_k b_k$, Jensen's inequality for the logarithm gives $\sum_{p_i>0}p_i\log(q_i/p_i)\le\log\sum_{p_i>0}q_i\le0$. Taking the uniform probabilities and $b_i=t_{ji}^s$ in \eqref{powers}, define the harmonic functions
\begin{equation}\label{hj}
 h_j(\lambda)=-\frac{\sum_i\log t_{ji}(\lambda)}{N_j\log N_j}.
\end{equation}
For every fixed parameter they satisfy
\begin{equation}\label{hbound}
 h_j(\lambda)\ge\frac1s-\frac{\log C_{s,\lambda}}{s\log N_j}.
\end{equation}
The comparability at $a$ and \eqref{samples} show
\[
 h_j(a)=\frac{\log(R_j/r_j)+O(1)}{\log N_j}\longrightarrow\frac1{D(a)}.
\]
On each compact parameter set \eqref{sep} implies $h_j\ge-\log C/\log N_j$. Choose an exhaustion of $U$ by relatively compact connected subdomains containing $a$. On each such subdomain, after adding one fixed constant the functions are positive for all sufficiently large $j$. Harnack's inequality bounds them on compact subsets by their bounded values at $a$; the interior estimates for harmonic functions give equicontinuity there. By Arzel\`a--Ascoli and a diagonal subsequence, $h_j$ converges locally uniformly on $U$ to a finite harmonic function $h_a$. At each fixed $\lambda$, \eqref{hbound} holds along this same subsequence for every $s>D(\lambda)$, with $b$ chosen in between. Hence $h_a(\lambda)\ge1/s$ for every such $s$. If $D(\lambda)=0$ this contradicts finiteness by sending $s\downarrow0$. Otherwise sending $s\downarrow D(\lambda)$ proves $h_a\ge1/D$, which makes the limit positive. Its value at $a$ is the claimed contact value. If each $t_{ji}$ is invariant under a parameter symmetry, the same is true of the limit.
\end{proof}

\section{Holomorphic motions at unrestricted relative scales}\label{sec:motion}
We apply Lemma~\ref{support} to the Euclidean metric transported by the motion $g_\lambda$ defined below.

The extended $\lambda$-lemma and planar quasiconformal quasisymmetry theorem, in the form \cite[Theorems 2.3 and 2.5]{MY}, give global quasisymmetry of
\[
 g_\lambda=f_\lambda\circ f_a^{-1}
\]
with a control function $\eta$ common to every compact parameter set. Indeed compositions and inverses of the quasiconformal slices have bounded quasiconformal constants there, since $a$ is fixed and $|\lambda|$ stays below one. Fix a positive-dimensional parameter $a$, choose samples in $E_a$ as in \eqref{samples}, and suppress $j$ temporarily. Choose auxiliary points $y_i,w$ in the plane with $|x_i-y_i|=r/4$ and $|z-w|=R$. They need not belong to $E_a$. Set
\[
 L(\lambda)=|g_\lambda(z)-g_\lambda(w)|,\qquad
 t_i(\lambda)=\frac{|g_\lambda(x_i)-g_\lambda(y_i)|}{L(\lambda)}.
\]
All chosen points are fixed at parameter $a$. Each numerator and denominator is the modulus of a nowhere vanishing holomorphic function of $\lambda$, since each is a difference of values at distinct fixed preimages under $f_a$. Hence $\log t_i$ is harmonic and $t_i(a)=r/(4R)$.

Uniform quasisymmetry gives
\[
 |g_\lambda(x_i)-g_\lambda(z)|\le\eta(1)L,\qquad
 |g_\lambda(y_i)-g_\lambda(z)|\le\eta(5/4)L,
\]
because $|y_i-z|\le R+r/4\le5R/4$. The triangle inequality yields $t_i\le\eta(1)+\eta(5/4)$. Also $|x_i-y_i|/|x_i-x_k|\le1/4$ for distinct sample points. Comparing from centers $x_i$ and $x_k$ in turn gives
\[
 |g_\lambda(x_i)-g_\lambda(x_k)|
 \ge \frac{L}{\eta(1/4)}\max(t_i,t_k).
\]
If $x_i=z$ or $y_i=z$, the corresponding distance to $g_\lambda(z)$ vanishes and satisfies the upper bound. The pairs $x_i,y_i$ and $z,w$ remain distinct because $r,R>0$. These estimates verify all hypotheses of Lemma~\ref{support} for the metrics obtained by transporting Euclidean distance with $g_\lambda$. Each $E_\lambda$ is bounded since $f_\lambda$ fixes infinity and is a homeomorphism, and each dimension is finite, at most two. The lemma proves positivity and the contact majorant. Applying the construction at every parameter gives the infimum representation in Theorem~\ref{main}; if there is no positive-dimensional parameter the dimension is identically zero. The empty set is assigned dimension zero.

\subsection{Symmetry and an application to quasicircles}
For $E\subset\R$ and a symmetric motion, choose the auxiliary points on $f_a(\R)$. This is a proper embedded copy of the real line. From each of its points there is a continuous arc tending to infinity, so the intermediate value theorem gives the auxiliary points at exactly the prescribed positive distances. Then the preimages of all auxiliary points as well as all the sample points belong to $\R$. Symmetry of the motion implies that the moduli of the respective holomorphic differences, and thus all $t_{ji}$, are invariant under conjugation of the parameter. Lemma~\ref{support} yields symmetric $h_a$ even when $a$ is not real.

As an application, let $E=[u,v]\subset\R$ with $u<v$ and write $D(\lambda)=\dim_A E_\lambda$. Since $D\le2$, each $h_a-1/2$ is nonnegative and symmetric. For any nonnegative symmetric harmonic function $H$, the Poisson integral on the circle of radius $t$ with $0<k<t<1$ gives
\[
 H(ik)\ge\frac{1-(k/t)^2}{1+(k/t)^2}H(0).
\]
To check this, write the Poisson kernel at $ik/t$ and average its values at conjugate angles, using symmetry of $H$. With $q=k/t$, this average is $(1-q^2)(1+q^2)/((1+q^2)^2-4q^2\sin^2\phi)$, bounded below by $(1-q^2)/(1+q^2)$. Integrate and let $t\uparrow1$. Applying the estimate to each $h_a-1/2$ and taking the infimum gives
\[
 \frac1{D(ik)}-\frac12\ge\frac{1-k^2}{1+k^2}
 \left(\frac1{D(0)}-\frac12\right)
 =\frac{1-k^2}{2(1+k^2)}.
\]
Here $D(0)=1$ because a nondegenerate compact interval has Assouad dimension one. It follows that $D(ik)\le1+k^2$. The symmetric interval representation of quasicircle arcs used in \cite[Lemma 6.1]{MY} (following Smirnov) then proves $\dim_A\Gamma\le1+k^2$ for a $k$-quasicircle. More explicitly, split the original circle into finitely many proper closed arcs and use a M\"obius pole outside each arc to put it in a bounded real interval. Use the corresponding image pole outside its image arc; the coordinate changes are bi-Lipschitz on the compact arcs in question and preserve the quasiconformal constant. Apply the interval bound in the symmetric representation, and use finite stability of Assouad dimension. This applies the harmonic support theorem to the Assouad version of the quasicircle estimate, extending the quasi-Assouad bound in \cite[Corollary 1.14]{MY} and the Hausdorff bound of Smirnov discussed there.

\subsection{Variable contraction on a symbolic tree}
The support mechanism is not restricted to Euclidean realizations. Consider the space of infinite paths in a rooted, locally finite tree, with at least two children at every vertex and uniformly bounded branching. At each parameter assign each vertex a positive diameter $d_v(\lambda)$ with harmonic logarithm, strictly decreasing along descendants. Suppose on compact parameter sets all child-to-parent ratios are between fixed numbers $0<c_1\le c_2<1$. Give distinct paths the distance equal to the diameter of their last common vertex. Every cylinder has the assigned diameter because there are at least two children, and this prescription is an ultrametric. Bounded branching and uniform decay supply finite Assouad dimension at every parameter by counting successive cylinders.

At a fixed sampling parameter $a$, an outer ball containing the sample is a cylinder (with the root used at large scale), chosen by the first ancestor with diameter below the ball radius. Its diameter is comparable to $R_j$ when $R_j$ is below the root diameter. The Assouad samples may be chosen with this outer-radius restriction. For each sample path choose the first deeper vertex whose diameter at $a$ is strictly below $r_j$; its diameter is comparable to $r_j$ by the lower ratio bound. Distinct sample paths separate before either such vertex because their distance at $a$ is at least $r_j$. Thus at every parameter their last-common-vertex diameter is at least each of the two chosen inner diameters. With $L_j$ the outer-cylinder diameter and $t_{ji}$ the inner-to-outer diameter ratio, \eqref{sep} holds with constant one; the logarithms are harmonic. The conclusion of Lemma~\ref{support} applies to the tree ultrametric family. In particular the reciprocal dimension is inf-harmonic when positive, even when the contraction ratio varies between vertices and parameters.

\section{A joint realization of four dimension functions}\label{sec:real}
We first verify the necessary conditions in Theorem~\ref{real}. For a bounded set the standard inequality $\dim_P E\le\overline{\dim}_B E\le\dim_{qA}E\le\dim_A E$ holds. The middle inequality follows from covering the set by finitely many fixed balls of radius $R<1$ and applying the restricted local estimate for all sufficiently small $r<R^{1+\theta}$, then letting $\theta\downarrow0$. If the upper box dimension is zero, given $\epsilon>0$ the global bound is $N_r(E)\le C_\epsilon r^{-\epsilon}$. For the restricted local scales one has
\begin{equation}\label{scale}
 \log(1/r)\le(1+1/\theta)\log(R/r).
\end{equation}
Since $\log(1/r)>(1+\theta)\log(1/R)$, we have $\log(R/r)>\theta\log(1/r)/(1+\theta)$. Consequently the local bound at fixed $\theta$ has exponent $\epsilon(1+1/\theta)$, and sending $\epsilon$ to zero gives $d_\theta=0$, hence $\dim_{qA}E=0$. The nonzero reciprocal conditions for $P,B$ follow from \cite[Theorems 1.3 and 1.4]{FRY}, for $Q$ from \cite[Theorem 1.9]{MY}, and for $A$ from Theorem~\ref{main}. This proves the necessity of the conditions in Theorem~\ref{real}.

\subsection{Countable harmonic data and a uniform grid construction}
For each nonzero $\psi\in\{P,B,Q,A\}$ choose a countable family of harmonic functions $h$ whose infimum is $1/\psi$ and with $h\ge1/2+\delta_h$ for some $\delta_h>0$. To see this, begin with its given positive harmonic majorants. For each rational $v$, the open set $\{1/\psi<v\}$ is the union of the open sets $\{h<v\}$ in that family. By second countability take a countable subcover for each such threshold. Their union over rational thresholds still has infimum $1/\psi$. Finally replace every chosen harmonic function by the countable family of its shifts $h+1/l$, $l=1,2,\dots$. These shifts still have infimum $1/\psi$, and each has a strictly positive gap above $1/2$. If $\sup A<2$, all of these functions for the four types share a uniform positive gap above $1/2$ since $\psi\le A$.

Write $M=m^2$ for an integer square with $m\ge2$ large enough that $M^{-\delta_h}\le1/100$. In the uniform gap case fix the same $M$ for all functions. On the simply connected disk choose a holomorphic $F$ with real part $h$ and define
\[
 \alpha(\lambda)=M^{-F(\lambda)},\qquad
 \rho(\lambda)=|\alpha(\lambda)|=M^{-h(\lambda)}
 \le\frac{1}{100m}.
\]
Use the $M$ complex numbers $c_{ab}=(a+ib)/(4m)$, $0\le a,b<m$, as centers. For fixed parameter let $K_h$ consist of the sums
\[
 c_{\omega_1}+\alpha c_{\omega_2}+\alpha^2c_{\omega_3}+\cdots
\]
over all infinite words of the $M$ letters. We may restrict to words of length $k$ followed by the zero letter to obtain a finite subset $K_h^{(k)}$ of cardinality $M^k$. The series converges uniformly, even over all parameters and words, since $|c_{ab}|<\sqrt2/4$ and $\rho\le1/200$. Every value lies in $B(0,1/2)$ and each fixed-word value is holomorphic. The first-level images of the closed unit disk under $z\mapsto c_{ab}+\alpha z$ have mutual distance at least
\[
 1/(4m)-2\rho\ge20\rho.
\]
At level $k$, any two different cylinders have mutual distance at least $20\rho^k$: take their first differing letter, say at level $l\le k$, and scale the first-level separation by $\rho^{l-1}\ge\rho^{k-1}$. Each such cylinder has diameter at most $\rho^k$ because the set lies in a disk of radius $1/2$. This also proves injectivity of both the finite and infinite codes. Zero tails are genuine subsets of the infinite code set.

For this parameter put $s=1/h$, so $\rho^s=1/M$. Every infinite set and each finite truncation satisfy the same local estimate
\begin{equation}\label{local}
 N_r(K\cap B(z,R))\le M^2(R/r)^s\quad(0<r<R).
\end{equation}
If $r\ge1$, one covering set suffices. Otherwise let $k$ be the least integer with $\rho^k\le r$; let $\ell$ be the greatest integer with $\rho^\ell\ge R$ if $R<1$, and let $\ell=0$ otherwise. When $R<1$, two distinct level-$\ell$ cylinders are separated by at least $20\rho^\ell\ge20R$ for $\ell>0$, so the ball can meet at most one; for $\ell=0$ the unique root suffices. Since $r<R$, $k\ge\ell$. The finite truncations are subsets of the infinite code set, so the bound by the same $M^{k-\ell}$ level-$k$ cylinders applies at every truncation depth. There are at most $M^{k-\ell}$ relevant descendants, of diameter at most $r$. The choice of levels gives $\rho^k>\rho r$ and $\rho^\ell<R/\rho$ (also when $R\ge1$), whence
\[
 M^{k-\ell}=(\rho^\ell/\rho^k)^s\le M^2(R/r)^s.
\]
This establishes the claimed uniform bound independently of truncation depth. Also the infinite uniform product measure assigns each level-$\ell$ cylinder mass $M^{-\ell}=(\rho^\ell)^s\le MR^s$ when $R<1$. A nonempty set of diameter $d\in(0,1/2)$ lies in an open ball of radius $2d$ about any of its points and therefore has mass at most $M(2d)^s$. Singletons have zero mass because every point belongs to cylinders of mass $M^{-\ell}\to0$. Summing the bounds over any sufficiently fine countable cover gives $\mathcal H^s(K_h)\ge (M2^s)^{-1}>0$ in the diameter convention, hence $\dim_H K_h\ge s$. Together with \eqref{local} and the general dimension inequalities, the infinite set has all six dimensions (Hausdorff, packing, lower and upper box, quasi-Assouad and Assouad) equal to $s$.

\subsection{Four types of blocks and a holomorphic extension}
If $A\equiv0$, take a singleton with constant motion. Otherwise list all harmonic functions from the countable data, marking each by its type $P,B,Q,A$, in a sequence in which each occurs infinitely often. Types that vanish identically contribute no entries. Denote the data of entry $j$ by $u_j,F_j,M_j$ and the corresponding sets of the grid construction by $K_j$ or $K_j^{(k_j)}$. If $Q$ is nonzero, then $B$ is everywhere positive by the necessary zero condition. Choose one positive harmonic $g\ge1/B$ and one holomorphic $G$ with $\Re G=g$.

Set $W_0=0$ and choose scales and depths recursively:
\begin{equation}\label{W}
 W_j=j^2\left(10+W_{j-1}+\log M_j+\sum_{i<j}T_i\right).
\end{equation}
For each finite block put $T_j=k_j\log M_j$, its logarithmic cardinality, and put $T_j=0$ for an infinite $P$ block. The choices are
\begin{center}
\begin{tabular}{ccc}
\toprule
Type & Depth $k_j$ & Complex scale $\beta_j(\lambda)$ \\
\midrule
 $P$ & $\infty$ & $e^{-W_j}$ \\
 $B$ & $\lceil j^2W_j/\log M_j\rceil$ & $e^{-W_j}$ \\
 $Q$ & $\lceil j^2W_j/\log M_j\rceil$ & $e^{-W_j-T_jG(\lambda)}$ \\
 $A$ & $j$ & $e^{-W_j}$ \\
\bottomrule
\end{tabular}
\end{center}
Write $\sigma_j=|\beta_j(\lambda)|$; it equals $e^{-W_j}$ except for $Q$ blocks, for which $\sigma_j=e^{-W_j-g(\lambda)T_j}$. In all cases $\sigma_j\le e^{-W_j}<2^{-j-5}$ by \eqref{W}. At parameter $\lambda$ place the appropriate block at
\[
 E_{j,\lambda}=2^{-j}+\beta_j(\lambda)K_j(\lambda),
 \qquad E_\lambda=\{0\}\cup\bigcup_{j\ge1}E_{j,\lambda},
\]
where $K_j$ denotes the indicated infinite or truncated set. At every parameter the blocks lie in disjoint disks of radius at most $\sigma_j/2$ about $2^{-j}$; they avoid $0$ and $1$. Their only possible limit point across unbounded indices is zero. Thus $E_\lambda$ is compact and the formulas, including the fixed point zero, define a holomorphic motion starting from $E_0$. Indeed the code is injective within each block and disjoint across blocks, the individual coordinate functions are holomorphic, and the map agrees with the identity at zero parameter by using the parameter-zero coordinates as labels. Add the fixed points $1,\infty$ and apply S\l odkowski's extension theorem (the extended $\lambda$-lemma, see \cite{FRY}) to obtain the normalized sphere motion. This extension agrees with all the designated trajectories.

\subsection{Lower bounds}
Fix $\lambda$ for the remainder of the dimension calculations, and suppress it in real scales and harmonic values. Infinite $P$ blocks have Hausdorff and packing dimensions $1/u_j$ by the grid calculation. Hausdorff and packing dimensions are countably stable; all other blocks are finite. Therefore both the Hausdorff and packing dimensions of the union equal the supremum over $P$-type $1/u_j$, namely $P(\lambda)$, and both are zero if there are no $P$ blocks.

For each finite block, write
\[
 R_j=\sigma_j,\qquad r_j=\sigma_j\rho_j^{k_j}
                   =\sigma_j e^{-u_jT_j}.
\]
It contains $e^{T_j}$ points mutually separated by at least $20r_j$, all in $B(2^{-j},R_j)$. The center is in the block (the zero word). Therefore these points give both a global and local lower bound $e^{T_j}$ for diameter-$r_j$ covering counts. Consider the repeated subsequence of a fixed chosen majorant $h$, so its value and its $M$ are fixed throughout the subsequence.

For type $B$, $T_j\ge j^2 W_j$, and
\[
 \frac{\log N_{r_j}(E_\lambda)}{\log(1/r_j)}
 \ge\frac{T_j}{W_j+hT_j}\longrightarrow1/h,
\quad r_j\to0.
\]
For type $Q$ the relative log-ratio and the outer absolute log-scale are
\[
 \log(R_j/r_j)=hT_j,\qquad \log(1/R_j)=W_j+gT_j.
\]
For any fixed $0<\theta<h/g$, large indices satisfy $hT_j>\theta(W_j+gT_j)$ because $W_j/T_j\to0$. This is precisely the restricted test $r_j<R_j^{1+\theta}$. Since $R_j/r_j\to\infty$, the lower bound at these local scales rules out every exponent strictly below $1/h$, hence $d_\theta\ge1/h$ for such $\theta$. For type $A$, $T_j=j\log M_j\to\infty$ along the subsequence, and $\log(R_j/r_j)=hT_j$. No restricted scale condition is required, so $\dim_A E_\lambda\ge1/h$. Taking the supremum over the respective repeated majorants yields the lower bounds $B,Q,A$, including zero types when the corresponding lower bound is automatic.

\subsection{Absolute scale bounds and the lower box dimension}
Write $L=\log(1/r)$, and take $r\downarrow0$. The blocks with centers $2^{-j}\le r$ lie in a disk of radius $2r$ and can be covered by a bounded number of diameter-$r$ sets. There are only $O(1+L)$ remaining blocks. Those with $\sigma_j<r$ cost at most one set each. For an effective block $\sigma_j\ge r$, we have $W_j\le L$ and \eqref{W} gives
\[
 \log M_j\le L/j^2,
 \qquad T_j\le L/j\quad\text{for type }A.
\]
The first bound implies $M_j^2=e^{o(L)}$ uniformly over effective blocks: for a fixed cutoff $J$, the finitely many $j<J$ contribute a fixed maximum, while for $j\ge J$ the logarithm divided by $L$ is at most $2/J^2$. Let $L\to\infty$ and then $J\to\infty$. The same argument gives the uniform bound $e^{T_j}=e^{o(L)}$ on effective $A$ blocks.

For effective $P$ and $B$ blocks, the grid bound \eqref{local} after scaling, with $R$ equal to their enclosing radius $\sigma_j$, gives at most $M_j^2r^{-B}$ sets, since $1/u_j\le B$ and $\sigma_j\le1$. Each effective $Q$ block costs at most $e^{T_j}\le e^{BL}=r^{-B}$ because $L\ge W_j+gT_j\ge gT_j$ and $g\ge1/B$. Each effective $A$ block costs $e^{o(L)}$. Summing the $O(1+L)$ contributions, their uniform subexponential factors and the tail bound proves $\overline{\dim}_B E_\lambda\le B$. The same counting argument restricted to the union of the $P$ blocks and zero gives upper box dimension at most $P$; if there are no such blocks this union is just zero.

To calculate the lower box dimension, take $r_j^*=e^{-W_j/2}$ along the indices $j\to\infty$. The finite blocks with index $i<j$ have total cardinality bounded by
\[
 j\exp\left(\sum_{i<j}T_i\right)=e^{o(W_j)}
\]
because \eqref{W} bounds the sum by $W_j/j^2$. Every block with index $i\ge j$ has diameter at most $e^{-W_j}<r_j^*$, and their centers greater than $r_j^*$ occur only $O(1+W_j)$ times; the rest lie in the same bounded-cover tail. The $P$ union already has upper box dimension at most $P$. For each $\varepsilon>0$ the $P$ union costs $O_\varepsilon((r_j^*)^{-P-\varepsilon})$, and the other contributions are subexponential in $\log(1/r_j^*)=W_j/2$. Thus the lower box dimension is at most $P+\varepsilon$, and then at most $P$. The Hausdorff lower bound $P$ implies the reverse inequality.

\subsection{Quasi-Assouad and full Assouad upper bounds}
Fix $\theta>0$ and take $0<r<R^{1+\theta}<R<1$. Use the same absolute-scale decomposition with $L=\log(1/r)$. The tail at centers $\le r$ and ineffective blocks have the preceding bounds even when only their intersection with a given ball is covered. For each effective block of type $P,B,Q$, scale \eqref{local} to obtain
\[
 N_r(E_{j,\lambda}\cap B(x,R))\le M_j^2(R/r)^Q.
\]
This holds for all ball centers and even if the rescaled outer radius is greater than one. Effective $A$ blocks still cost $e^{o(L)}$. Using \eqref{scale}, the factors $O(1+L)$ and $e^{o(L)}$ are absorbed into $(R/r)^\epsilon$ for any fixed $\epsilon>0$ as $r\downarrow0$. If $r$ is bounded below, boundedness of the entire set gives a uniform constant for the covering count. Thus $d_\theta\le Q$ for every $\theta>0$ and $\dim_{qA}E_\lambda\le Q$.

If $A\equiv2$, the full Assouad upper bound follows from the covering estimate in the ambient plane. Otherwise $\sup A<2$ and the same fixed $M$ was used in all blocks. For any $0<r<R$ and any ball of radius $R$, at most one block with center $2^{-j}>8R$ meets the ball. Indeed two such centers differ by at least half their larger center, and their block radii sum to at most one sixteenth of that larger center, leaving a gap greater than $2R$. Among centers in $(r,8R]$, geometrical spacing gives at most $O(1+\log(R/r))$ blocks. The tail at centers $\le r$ costs a bounded number of diameter-$r$ sets. On every block, regardless of type or depth, \eqref{local} gives $M^2(R/r)^A$, since its local exponent $1/u_j\le A$. Hence the full local count is at most a fixed constant times
\[
 (1+\log(R/r))M^2(R/r)^A,
\]
and the logarithm is absorbed into $(R/r)^\epsilon$ for every $\epsilon>0$. This proves the full Assouad upper bound $A$ and completes the proof of Theorem~\ref{real}. For an unrestricted joint realization of $P,B,Q$, append $A\equiv2$ to any triple satisfying the necessary conditions above.

\begin{remark}[The boundary regime $\sup A=2$]
If $A<2$ pointwise and $\sup A=2$, the present construction requires unbounded $M_j=m_j^2$, because no common positive gap above $1/2$ is available for the majorants. At any positive truncation depth the $m_j^2$ first-level zero-tail points lie within radius $\sigma_j$ with separation at least $\sigma_j/(8m_j)$. Their logarithmic count divided by the logarithm of the relative scale ratio tends to $2$ as $m_j\to\infty$. Thus this grid construction forces full Assouad dimension $2$ independently of the absolute scales $\sigma_j$.
\end{remark}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}